\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand\F{\mathbf F}
\newcommand\Z{\mathbf Z}
\newcommand\Q{\mathbf Q}
\newcommand\wpas{\mathcal P}
\newcommand\Tr{\operatorname{Tr}}
\newcommand\Res{\operatorname{Res}}
\title{Prescribed Class-Number Increments in Noncommutative Function-Field Towers}
\author{requirebuzz}\date{}
\begin{document}
\maketitle
\begin{abstract}
Over one ordinary elliptic curve over \(\F_2\) we construct geometric towers totally ramified at a single rational point, with a fixed two-dimensional noncommutative uniform pro-\(2\) group. Their class-number valuations contain arbitrary independently prescribed nonnegative increments. For finite sets of choices at each coordinate the entire upper ramification filtration can be held fixed. This disproves Wan's Conjecture 5.1(2) in its finitely ramified representation setting. The construction rests on inverse realization of integral class-group presentations by lifting Frobenius to arbitrary finite precision in central extensions.
\end{abstract}

\section{Statements}
Write \(\wpas z=z^2-z\). Fix a finite field \(k\) of characteristic \(2\). Our base curve is the smooth model of
\[
 \wpas z=D(t)=L(t)+\sum_{i=1}^m b_i(t),
\]
where \(m\ge1\), the \(t_i\in k\) are distinct, \(L\) has positive odd degree, and \(b_i\) is a polynomial of odd positive degree \(d_i\) and zero constant in \(1/(t-t_i)\). Write \(O\) for the point over infinity. The geometric \'etale Tate module \(T_0\) of the base has a basis lifting the branch-point differences modulo \(2\) (proved below); set \(F_0=(1-\Phi)/2\) in that basis, with arithmetic Frobenius \(\Phi\).

\begin{theorem}[Inverse realization]\label{thm:inverse}
Let \(\Gamma\) be a countably based pro-\(2\) group and \(\Lambda=\Z_2[[\Gamma]]\). For an endomorphism \(B\) of the free left module \(\Lambda^m\), assume that \(B_N\) is rationally invertible for every open normal \(N\), and \(\operatorname{im}B_\Gamma=\operatorname{im}F_0\). Subscripts denote coinvariants. There is a geometric \(\Gamma\)-tower over the base, totally ramified only at \(O\), in which
\[
 T_U=\Z_2[U\backslash\Gamma]^m,\quad
 (1-\Phi_U)/2=B_U W_U,\quad
 J_{Y_U}(k)[2^\infty]=\operatorname{coker}(2B_U)
\]
for every open \(U\), with one \(\Lambda\)-automorphism \(W\). Norms are projections, pullbacks are transfers, and conjugations are the natural coset maps. The norm limit has the exact presentation \(0\to\Lambda^m\xrightarrow{2B}\Lambda^m\to\varprojlim_U J_{Y_U}(k)[2^\infty]\to0\).
A compact family of such matrices admits realizations with common upper ramification groups in all finite normal quotients. If the base may be chosen, the image condition at augmentation can be dropped, for any \(k\) containing \(m\) distinct elements.
\end{theorem}

\begin{theorem}[Prescribed increments]\label{thm:increments}
Take \(k=\F_2\), \(D=t+t^{-1}\), and \(G=\Z_2\rtimes\Z_2\) with \(yxy^{-1}=x^5\). For any nonnegative integers \(r_\ell\), \(\ell\ge2\), there is such a \(G\)-tower. At standard level \(G_n=\langle x^{2^n},y^{2^n}\rangle\) the class number satisfies \(v_2(h_0)=2\) and, for \(n\ge1\),
\[
 v_2(h_n)=4^n+(n+3)2^n+\sum_{\ell=2}^n 2^{\ell-1}r_\ell .
\]
The geometric and rational \(2\)-ranks both equal \(4^n\). For coordinatewise finite sets of \(r_\ell\), all upper ramification groups and the genera of all intermediate layers can be held fixed across the family.
\end{theorem}

\section{Tate lattices and their first Frobenius term}
Let \(C/\mathbf P^1_k\) have finite \(2\)-group \(P\), be totally ramified only at infinity, and split every \(t_i\). Suppose inertia in the compositum \(Y_C\) with the horizontal cover is \(P\times C_2\); let \(\tau:z\mapsto z+1\). Write \(S\) for the rational points over the \(t_i\), \(A=H^0(C-\infty,\mathcal O_C)\), \(K=k(C)_\infty\). Deuring--\allowbreak Shafarevich gives \(2\)-rank zero for \(C\) and \(|S|\) for \(Y_C\). The map \(A/\wpas A\to K/\wpas K\) is an isomorphism: in the principal-parts exact sequence \(0\to A/k\to K/\mathcal O_K\to H^1(C,\mathcal O_C)\to0\), Frobenius on the last term is nilpotent, hence \(\wpas\) is bijective there. It is injective on principal parts by pole order; constants give \(k/\wpas k\) on both sides and \(\wpas\) is bijective on the local maximal ideal.

For \(Q\in S\) over \(t_i\), prescribe principal part \(b_i\) only at \(Q\) on the affine curve, then add a function in \(A\) to obtain \(b_Q\in\wpas K\) at infinity. Representatives differ by \(\wpas A\). Put
\[
 E_{Q,R}=\Tr_{k/\F_2}\bigl((b_Q-\mathbf1_{Q=R}D)(R)\bigr).
 \tag{1}
\]
On extension, pullback of \(b_Q\) equals the sum of upper \(b_{Q'}\) over \(Q\) modulo \(\wpas\); summation over corresponding rows in a fixed upper column therefore gives (1) downstairs.

Put \(M=|J_C(k)|\), which is odd. The classes \(e_R=M(\widetilde R-\widetilde\infty)\) belong to \(J_{Y_C}[2]\). A principal combination is defined by a function whose quotient with its \(\tau\)-translate is a constant squaring to \(1\). It descends to \(C\), so the coefficients are even. Thus the \(e_R\) are a basis modulo \(2\). They are the \(2\)-parts of the branch-point differences and norm takes each one to the corresponding lower basis element. On the Tate lattice \(\tau=-1\) since \(1+\tau\) factors through \(J_C\).

We show that \(F_C=(1-\Phi)/2\) reduces to \(E\). Choose local roots \(\wpas\xi=b_Q\) at all geometric points of \(Y_C\). At \(\widetilde Q\) use \(z+\eta\) with \(\wpas\eta=b_Q-D\) downstairs; elsewhere use roots downstairs at fixed points, a \(k\)-local root at infinity, and equivariant choices in free orbits. Then \(\tau^{-1}\xi-\xi=\mathbf1_{\widetilde Q}\). For a nonzero rational function \(w\), the sum \(\mathcal S(w)=\sum_v\Res_v \xi_v\,d\log w\) lies in \(\F_2\), since Cartier fixes \(d\log w\) and its squared difference is the global residue sum of \(b_Q\,d\log w\). Choose a degree zero divisor \(d\) with \((\tau-1)[d]=[e_R]\); choose \(w,u\) with
\[
 \operatorname{div}w=e_R-(\tau-1)d,\qquad
 \Phi d-d=\sum_P a_Pe_P+\operatorname{div}u .
\]
The quotient \(w/\Phi w\) is \(\tau u/u\) up to a constant; its \(\mathcal S\)-value is \(\operatorname{ord}_{\widetilde Q}u=a_Q\pmod2\), using rationality of \(\widetilde Q\). Applying Frobenius inside the residue sum instead gives \(\sum_v(\Phi\xi-\xi)_v\operatorname{ord}_v(\Phi w)\). The root differences are in \(\F_2\) and are \(\tau\)-invariant, killing the translate difference in \(\operatorname{div}(\Phi w)\). At infinity the root difference vanishes and at \(\widetilde R\) it is exactly (1), using \(\Phi z=z\) on the diagonal. Multiplication by \(\tau-1=-2\) identifies this with \(F_C\bmod 2\).

Choosing one lift in each free orbit of branch points now gives a free \(\Z_2[P]\)-basis. Norms are onto and compatible lifts can be chosen: lift first modulo \(2\), and correct the remaining even difference using surjectivity. The same basis description gives the corresponding isomorphism on coinvariants for nonnormal subgroups. Frobenius has no fixed vector rationally because rational torsion over \(k\) is finite. Fixed points in \(T[1/2]/T\) are therefore naturally \(T/(1-\Phi)T\).

\section{Independent linear residue functionals}
Set \(H=\prod_i(t-t_i)^{d_i+1}\), \(\mathcal H=Hk[t]\). Adjoin a root \(\wpas y=h\) for \(h\in\mathcal H\), with an independent new inertia character at infinity. Label points above \(Q\) by \(Q_\alpha\), \(y=\alpha\in\F_2\). Choose \(\wpas\beta_Q=b_Q\) in \(K\); take \(\omega_R=d\log f_R\) with \(\operatorname{div}f_R=M(R-\infty)\). Then in the enlarged cover,
\[
 E_{Q_1,R_0}=\Tr_{k/\F_2}\Res_\infty h\beta_Q^2\omega_R. \tag{2}
\]
Indeed take \(g\in A\) locally congruent to \(h\beta_Q^2\bmod\wpas K\). By \(\wpas(y\beta_Q)=yb_Q+h\beta_Q^2\) the representative \(yb_Q+g\) splits at infinity. Its sole finite principal part is at \(Q_1\), since \(h\) vanishes to order \(d_i+1\) and the same is true for \(y-\alpha\) near \(Q_\alpha\). Its value at \(R_0\) is \(g(R)\), even when \(Q=R\). Apply the residue theorem to \(g\omega_R\); the local \(\wpas K\) difference has trace of residue zero by Cartier.

With \(Q=Q_i\) one point in each orbit and \(R\) arbitrary, the functionals on the right of (2) are independent on \(\mathcal H\). For a relation let \(\eta_i=\sum_R c_{iR}\omega_R\), and set \(\Omega=\sum_{i,\gamma\in P}(\gamma\beta_{Q_i})^2\gamma\eta_i\). Compatibility of trace and residues gives \(\Tr_{k/\F_2}\Res_\infty h\Omega=0\) on \(\mathbf P^1\). Testing \(h=aHt^j\) for all \(a\in k,j\ge0\) kills every negative power of \(H\Omega/dt\) in the \(1/t\)-expansion, so it is rational. The \(\gamma b_{Q_i}\) have individual odd poles at mutually distinct finite points and thus independent Artin--Schreier classes. In the compositum generated by their roots one may change any single root by \(1\); applying that automorphism to the rational equality forces \(\gamma\eta_i=0\). Taking residues at the \(R\)'s yields \(c_{iR}=0\).

\section{Lifting to any finite precision}
Consider a central extension \(1\to\langle s\rangle\to P'\to P\to1\) with \(s^2=1\). Given the \(P\)-cover \(C\) and its basis, every lift of its Frobenius matrix \(F_C\) modulo \(2^a\) to \(\Z_2[P']\) occurs with compatible basis and with any sufficiently large odd new last upper jump \(D_*\) over \(\mathbf P^1\).

A weak lift on the affine line exists: the \(H^2\) of its fundamental group with coefficients \(\F_2\) injects into \'etale \(H^2\) by the low-degree spectral sequence (every class in the covering \(H^1\) dies in a finite covering), and the latter vanishes by Artin--Schreier and affineness. By a central polynomial twist, using interpolation of traces, kill the split points' central Frobenius. Over \(C-\infty\) write the lift as \(\wpas y_0=f\), \(f\in A\), with action on \(y_0\) by additive translations in \(A\). Choose \(y_0=0\) at the chosen representatives, by interpolation in \(A\). Retain the action and twist by
\[
 h=Ht^{D_*-\deg H}+w,\qquad w\in\mathcal H,\quad\deg w<D_*.
\]
The labels remain fixed. At \(D_*\) the new quotient character is nontrivial and the old weak lift and horizontal cover trivial, so in the compositum with the horizontal cover the upper groups are full inverse images of the old upper groups up to \(D_*\), and trivial afterwards by the quotient rule. In particular the new cover is a genuine totally ramified lift and has no new finite branch points.

Choose auxiliary directions of distinct odd degrees above the old jumps and below \(D_*\); let their \(\F_2\)-span be \(V_*\). Nonzero combinations have distinct highest jumps, ensuring their compositum is independent of the old lift and the horizontal cover. For each coset \(h_0+V_*\) the combined vertical group is \(P'\times V_*^\vee\), with quotient at \(h_0+u\) given by \((g,\lambda)\mapsto gs^{\lambda(u)}\). On this compositum use one basis at chosen representatives with all auxiliary roots zero, norm-compatible with \(C\), then project it to all the quotients in the coset. This fixes the needed coherent choices within each coset.

With representatives \(\tilde\gamma\) of \(P\), write coefficients of the lifted matrix as \(A_\gamma+(s-1)B_\gamma(h)\) against \(\tilde\gamma\); only the \(d=m^2|P|\) coordinates in \(B(h)\) vary. Here \(B(h)\) is not the matrix in Theorem~\ref{thm:inverse}. For a nontrivial additive character of \((\Z/2^a)^d\) use \(c\cdot B(h)/2^j\) with \(c\not\equiv0\bmod2\), \(1\le j\le a\). For independent \(u_1,\ldots,u_j\), the \(j\) successive differences multiply a combined coefficient by \(\prod_i(s^{\lambda(u_i)}-1)\), and a possible additional power of \(s\). This vanishes unless all \(\lambda(u_i)=1\), and \((s-1)^j=(-2)^{j-1}(s-1)\). Modulo \(2^j\) the additional power of \(s\) changes only the irrelevant sign. Thus
\[
 \Delta_{u_j}\cdots\Delta_{u_1}\big(c\cdot B(h)\big)
 \equiv 2^{j-1}\mathcal L_c(u_1,\ldots,u_j)\pmod {2^j}. \tag{3}
\]
Here \(\mathcal L_c\) pairs \(c\bmod2\) with the mod-\(2\) matrix of the old cover with just these auxiliary roots adjoined, extracting the coefficient where all \(j\) auxiliary coordinates equal \(1\). This follows by summing the two lifts in the \(s\)-direction and forgetting unused auxiliary directions using norm compatibility. A matrix with input at one orbit representative and varying output becomes one with output at a representative and varying input by simultaneously translating both by the inverse output label. This is a coordinate permutation, preserving the all-ones auxiliary label. After the first \(j-1\) independent directions are fixed, translate the last coordinate simultaneously to read row \(1\), column \(0\). The distinct columns for a fixed row now have all previous auxiliary labels fixed at \(1\). Equation (2) and its independence show (3) is a nonzero linear functional of the last direction, independent of \(h\). Only its residue formula, not an auxiliary-cover formula, is used on directions that fail independence.

For each positive integer \(N\), choose \(N\) independent initial directions in \(\mathcal H\) of distinct high odd degrees and let \(V\) be their span. For every character and every independent \((j-1)\)-tuple in \(V\), add a direction with \(\mathcal L_c=1\) and odd degree above all previous choices. This is possible by adding a fixed direction with value \(1\) to an arbitrarily high odd monomial multiple of \(H\) if necessary. Take \(V_*\) to contain these finitely many choices. With the uniform twist average and \(\psi=\exp(2\pi i c\cdot B/2^j)\), repeated Cauchy--Schwarz and averaging over \(V\) bound \(|\mathbf E\psi|^{2^{j-1}}\) by the mean absolute bias of the \((j-1)\)-fold differenced phases. For independent tuples this bias is zero, by translation by the final selected direction in (3), which reverses the sign; this includes the empty tuple for \(j=1\). The probability of dependent tuples is at most \(\sum_{i=0}^{j-2}2^{i-N}\). This bound tends to zero, and taking \(D_*\) beyond the finitely many degrees required for a given \(N\) makes the argument uniform. Finite Fourier inversion proves that every desired lifted matrix occurs.

\section{The integral realization}
Refine a countable cofinal chain of finite quotients to central extensions of order \(2\), possible since each nontrivial normal subgroup of a finite \(2\)-group meets the center nontrivially. Start with \(F_0=B_\Gamma W_0\), possible by equality of images and rational invertibility. If \(F_P=B_P W_P\), lift \(W_P\) to an automorphism \(\widetilde W\) over \(\Z_2[P']\): invertibility is determined by augmentation modulo \(2\), since the group ring is local. Lift \(F_P\) so that \(F_{P'}\equiv B_{P'}\widetilde W\bmod2^a\) with \(2^a B_{P'}^{-1}\) twice integral. Now take
\[
 W_{P'}=\widetilde W+B_{P'}^{-1}(F_{P'}-B_{P'}\widetilde W).
\]
It is integral, congruent to \(\widetilde W\bmod2\), and reduces exactly to \(W_P\) by rational invertibility. Taking the inverse limit proves the automorphism assertion. Norm equals coset projection by the branch bases. Pullback equals transfer because on a normal layer above any subgroup the composite of norm and pullback is subgroup summation and norm is onto; factoring through an intermediate layer groups those summed terms by its cosets. These maps commute with Frobenius. Exactness at the limit follows from finite-layer injectivity and surjective transition maps on the free lattices. This works unchanged up to the terminal quotient for finite \(\Gamma\).

In a compact family rational inverses at each finite level have uniformly bounded denominators, so one can take a common \(a\). Inductively keep finitely many possible covers and bases at each step, one per residue class for each lower history, and choose one sufficiently large \(D_*\) across them. All upper groups of each horizontal-vertical compositum then coincide. Pass to the vertical subgroup over \(Y\) using lower-numbered intersections and renumbering, then use the upper-numbered quotient formula for any normal layer. The different formula and lower groups also give equal genera for nonnormal intermediate curves.

To choose a base, work first with \(C=\mathbf P^1\), \(b_Q=b_i\). Interpolate \(b_i(t_j)\) for \(j\ne i\) and \(L(t_i)\) to obtain the desired augmentation modulo \(2\) from (1); the trace is onto, interpolation includes zero constant for \(b_i\), and sufficiently high odd degree is achieved by adding a polynomial vanishing at all interpolation nodes. For the central extension over \(P=1\), the lift can have matrix \(F_0+(s-1)C'\) with \(C'\) arbitrary to any finite precision. Quotient the horizontal-vertical product by \(\tau s\); this replaces \(D\) by \(D+h\), still of the stated horizontal form. Its Tate lattice is the \(s=-1\) specialization (branch bases, norm surjectivity and equal ranks), so its \(F_0\) is \(F_0-2C'\). It can be chosen sufficiently close to \(B_\Gamma\) to give the same integral image, by the same inverse correction. In particular, taking \(\Gamma=1\) and diagonal \(2B\) realizes any nontrivial finite abelian \(2\)-group; the trivial group is realized by \(\mathbf P^1\).

\section{The semidirect tower and the conjecture}
The base \(z^2+z=t+t^{-1}\) is ordinary elliptic by Riemann--Hurwitz and Deuring--\allowbreak Shafarevich, and its four rational points are over \(0,1,\infty\). Set \(r_1=0,\ u_\ell=2^{r_\ell}\) and
\[
 \begin{aligned}
 S_k&=-\sum_{j\ge1}2^{j-1}u_{k+j},\qquad b_k=S_k-S_{k+1},\\
 g&=2S_0+\sum_{k\ge0}b_k(x^{2^k}+x^{-2^k}-2).
 \end{aligned}
\]
Each group ring truncation of the last sum is finite; \(S_0\) is odd and \(2S_\ell-S_{\ell-1}=u_\ell\). Let \(B\) be right multiplication by \(y+\exp(4g)\). Its augmentation has valuation \(1\), giving the same image as \(F_0\) since \(v_2(h_0)=2\). At level \(n\ge1\) write \(Q=2^n\). After adjoining the \(Q\)-th roots of unity, the regular representation decomposes into \(Q\)-dimensional spaces with bases \(e_\zeta y^j\), \(e_\zeta=Q^{-1}\sum_{a=0}^{Q-1}\zeta^{-a}x^a\), \(0\le j<Q\). Right multiplication by \(y\) shifts cyclically, while \(\exp(4g)\) is diagonal with entries \(\exp(4g(\zeta^{5^j}))\). Since \(Q\) is even a block determinant is \(\exp(4QA(\zeta))-1\) for \(A(\zeta)=Q^{-1}\sum_jg(\zeta^{5^j})\). At \(\zeta=1\) the average is \(2S_0\). For order \(2^\ell\) the averages of \(x^{2^k}+x^{-2^k}\) are \(2,-2,0\) respectively for \(k\ge\ell,\ k=\ell-1,\ k<\ell-1\): in the last case order \(4\) cancels by opposite signs and at higher orders the \(5\)-orbit exhausts the units congruent to \(1\bmod 4\). Consequently \(A(\zeta)=2S_0-2\sum_{k<\ell-1}b_k-4b_{\ell-1}=2u_\ell\). Valuations of the determinant blocks are \(n+3\) at the trivial root and \(n+3+r_\ell\) at order \(2^\ell\). They are all finite; invertibility on all other finite quotients follows by cofinality and projection. Adding the \(Q^2\) valuation of the scalar \(2\) yields Theorem~\ref{thm:increments}. Coordinatewise finite products are compact and the maps to \(B\) continuous by the convergent series. The rank assertions follow from the lattice bases and the even relation matrix.

The faithful embedding \(x^ay^b\mapsto\left(\begin{smallmatrix}5^b&4a\\0&1\end{smallmatrix}\right)\) has reduction modulo \(2^{n+2}\) with kernel exactly \(G_n\), since \(v_2(5^b-1)=2+v_2(b)\) for \(b\ne0\). Its image has dimension \(2\). Wan's Conjecture 5.1(2) predicts eventual polynomial evaluation \(E(2^n,n)\) in this finitely ramified representation setting (the shift of index is immaterial). Subtract \(4^n+(n+3)2^n\), obtaining \(e_n\). The scaled first difference \(2^{1-n}(e_n-e_{n-1})=r_n\) would, if bounded for a polynomial expression, converge: positive exponential terms must vanish and its polynomial constant-exponent term must be constant. Alternating binary \(r_n\) contradict this even without a degree bound. Choosing \(r_n=j\bmod2\) on \(2^j\le n<2^{j+1}\) gives accumulation values \(0,1\) for \(e_n/2^n\) also along each fixed arithmetic progression, by the recursion \(e_n/2^n=(e_{n-1}/2^{n-1}+r_n)/2\). Thus the polynomial assertion fails on each fixed arithmetic progression. Unbounded choices can dominate any prescribed real growth sequence, without contradicting genus-dependent Weil bounds. Binary choices with fixed ramification give continuum many tails, since the difference recovers each \(r_n\). No assertion is made about Wan's Conjectures 5.2 or 5.3.

If \(r_n\) is binary and not eventually periodic, the valuation generating series is not rational over \(\Q\), since the difference of the residual series recovers the generating series for \(r_n\), after rescaling the variable. A rational series with coefficients in a finite set satisfies a deterministic finite-state eventual recurrence, hence is eventually periodic.

\section{Geometric rank and explicit first layers}
The Deuring--Shafarevich formula gives geometric rank stability, Wan's part (1). After taking a sufficiently deep base layer and passing to geometric components, let \(J\) be the resulting geometric pro-\(p\) group, \(I_v\) its inertia at one point over each possible branch point \(v\), and \(d_K(n)=[K:K\cap G(n)]\) for closed \(K\le J\). For deep congruence levels \(d_K(n)=c_Kp^{n\dim K}\): in a small chart the matrix logarithm identifies the subgroup with its Lie subspace intersected with a congruence lattice, and scaling the lattice by \(p\) scales the index by \(p^{\dim K}\). Deuring--\allowbreak Shafarevich gives, with \(r_0\) the deep base's geometric \(p\)-rank,
\[
 r_n-1=d_J(n)(r_0-1)+\sum_v (d_J(n)-d_J(n)/d_{I_v}(n)).
\]
This is polynomial in \(p^n\) of degree at most the dimension of the original representation image. It need not give the rational \(p\)-rank.

At the first standard layer one can take \(\wpas w_x=U,\ \wpas w_y=V\). If \(r_2=0\) take \((U,V)=(t^9+t^7+t^3,t^7+t)\); otherwise take \((t^3,t^{11}+t^7+t^5+t)\). The distinct odd pole orders of \(D,U,V\) give independent inertia and \(U(0)=V(0)=0\). In character order \((+,+),(-,+),(+,-),(-,-)\), Frobenius values are the unit roots of the double covers with right sides \(D,D+U,D+V,D+U+V\). Indeed their Tate lattices each have rank one by Deuring--\allowbreak Shafarevich; the corresponding quotients project to the four rational character spaces. Relevant finite data are:
\[
\begin{array}{c|c|l|r|r}
 r_2&\text{addition}&\#C(\F_{2^j}),\,1\le j\le g&P(1)&\alpha\bmod 256\\\hline
 \text{both}&0&4&4&165\\
 0&U&2,4,2,16,32&12&189\\
 0&V&4,8,10,32&48&209\\
 0&U+V&2,4,8,16,32&16&241\\
 >0&U&2,8&4&165\\
 >0&V&4,8,10,16,44,68&176&209\\
 >0&U+V&2,8,14,24,32,68&80&113
\end{array}
\]
The counts are two ramified points plus twice the number of nonzero \(t\)'s where the right side has absolute trace zero. Recover the zeta numerator \(P\) by Newton identities and functional equation and lift the odd root of \(X^{2g}P(1/X)\). From \(S_0\equiv-1-2u_2\bmod4\), the block values of \(B\) have valuations \(1,1,3,3\) in this order, and the componentwise quotient \((1-\alpha)/(2B)\bmod4\) is respectively \((3,1,3,1)\) or \((3,3,1,1)\). The inverse Fourier numerators are all divisible by four, and augmentation is odd; hence this quotient is an integral group-ring unit. The induction can start from the displayed first layer. To fix ramification across both alternatives use the general family construction instead.

The supplemental finite verifier checks this table, \(17\) determinants up to level \(4\) by direct noncommutative matrix elimination modulo \(2^{32}\), and \(105\) highest differences of orders \(1\) through \(7\). It is not a verification of all higher-layer point counts or of the infinite induction.

\section*{Sources and scope}
D. Wan, \emph{Class numbers and \(p\)-ranks in \(\Z_p^d\)-towers}, author manuscript, \href{https://webapps.math.uci.edu/~dwan/greenberg.pdf\#page=13}{author PDF, p.\ 13}, Section 5 and Conjecture 5.1. The result concerns rational class numbers, not geometric \(p\)-ranks or the separate question for representations of geometric origin.

\smallskip
AI tools used: ChatGPT
\end{document}